\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,68,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Initial vanishing of integral cohomology of finite groups}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ip}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathcal R}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\infl}{inf}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Map}{Map}
\newcommand{\dual}{^{\vee}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\title{\textbf{Initial vanishing of integral cohomology\\ of finite groups}}
\author{}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\maketitle
\vspace{-3em}

\section{The question and the reduction to one prime}

Is there an integer $b$ such that every nontrivial finite group has
nonzero integral cohomology in some degree $1\le i\le b$?
Adem \cite[p.~810]{Adem} and Milgram \cite[Introduction]{Milgram}
discuss the equivalent question for integral homology. We give a
negative answer.

\begin{thm}\label{main}
For every $N\ge1$ there is a nontrivial finite group $G$ such that
\[
                        H^i(G,\Z)=0\qquad(1\le i\le N+1).
\]
\end{thm}

All groups whose cohomology we compute are finite. Coefficient
groups can be infinite. Actions are trivial unless specified otherwise.
We use the long exact cohomology sequence, Shapiro's lemma, restriction
and transfer, the field K\"unneth formula and the classification of
extensions with abelian kernel by $H^2$ \cite{Brown,Weibel}.

\subsection*{Why perfect groups appear}

We may increase $N$ to at least three. Write $G_{\mathrm{ab}}=G/[G,G]$.
Cruz and Marczinzik \cite[Theorem~A]{CM} prove that
\[
             |G_{\mathrm{ab}}|\ \text{divides}\ |H^{2m}(G,\Z)|
                       \qquad(m\ge1).
\]
Thus $H^4(G,\Z)=0$ forces $G$ to be perfect, meaning $G=[G,G]$.
Then $H^2(G,\Z)\cong\Hom(G_{\mathrm{ab}},\Q/\Z)=0$.
Also $H^1(G,\Z)=\Hom(G,\Z)=0$ for every finite $G$.
So it suffices to arrange vanishing in degrees $3,\ldots,N+1$.
Every quotient of the resulting group must itself be perfect.

\subsection*{The coefficients}

Write $T_p=(\Q/\Z)[p^\infty]$ for the subgroup of elements of
$p$-power order. For $i>0$ we have
\begin{equation}\label{T}
 H^i(G,T_p)\cong H^{i+1}(G,\Z)_{(p)},
\end{equation}
where the subscript denotes the $p$-primary subgroup. Indeed, averaging
gives $H^i(G,\Q)=0$ for $i>0$. Use $0\to\Z\to\Q\to\Q/\Z\to0$
and decompose $\Q/\Z=\bigoplus_p T_p$.
Taking cochains commutes with this sum since $G$ is finite.
This also explains the shift in the homology formulation. The
universal coefficient theorem and divisibility of $\Q/\Z$ give
$H^i(G,\Q/\Z)\cong\Hom(H_i(G,\Z),\Q/\Z)$, which vanishes exactly
when $H_i(G,\Z)=0$.
Positive integral cohomology is finite since the bar resolution has
finite rank in each degree and transfer shows that $|G|$ annihilates it.
By \eqref{T} our goal is therefore
\begin{equation}\label{goal}
              H^i(G,T_p)=0\qquad(2\le i\le N,\ \text{every prime }p).
\end{equation}

At a fixed prime we repeatedly construct a larger group mapping onto
the previous one. In each degree we must kill the pullbacks of all
old classes and make sure no new classes appear. Section~\ref{infs} gives an estimate for this purpose.
Section~\ref{local} uses it to remove one degree. The auxiliary
modules used there are constructed in Section~\ref{auxsec}.
Section~\ref{global} then combines the primes.

\section{An estimate for inflation}\label{infs}

For a group $F$ and an $F$-module $V$, write $V^F$ for the fixed
subgroup. We use ordinary inhomogeneous cochains
$C^q(F,V)=\Map(F^q,V)$, with $C^0(F,V)=V$. In each degree these
cochains are an exact functor of the coefficient module.

\begin{lem}\label{inf}
Given an exact sequence $1\to X\to E\xrightarrow{\rho} H\to1$ and an $E$-module $V$,
let $a_i:H^i(H,V^X)\to H^i(E,V)$ be inflation, induced by pulling
cochains back along $\rho$ and including $V^X$ into $V$.
For $i\ge0$, whenever the factors on the right are finite,
\begin{equation}\label{estimate}
 |\coker a_i|\,|\ker a_{i+1}|\le
           \prod_{j=1}^i |H^{i-j}(H,H^j(X,V))| .
\end{equation}
In particular, when all factors are finite,
\begin{equation}\label{absolute}
       |H^i(E,V)|\le \prod_{j=0}^i |H^{i-j}(H,H^j(X,V))| .
\end{equation}
Here $H$ acts on $H^j(X,V)$ by conjugation on $X$ together with
the action on the coefficients, as explained below.
\end{lem}
\begin{proof}
First, to see why the action is well defined, restrict a free
$\Z E$-resolution $P_\bullet$ of $\Z$ to $X$. It is still free
over $\Z X$. On $\Hom_{\Z X}(P_\bullet,V)$ the action of $g\in E$
is $(g\varphi)(z)=g\varphi(g^{-1}z)$
\cite[Example~6.7.7]{Weibel}. For $g\in X$ this is $\varphi(z)$
by $X$-linearity. Thus the action factors through $H$.

Pullback is injective on cochains since $\rho$ is onto. Form the
quotient complex
\[
        D(V)=C^\bullet(E,V)/C^\bullet(H,V^X).
\]
Its long exact sequence gives
\[
       0\to\coker a_i\to H^i(D(V))\to\ker a_{i+1}\to0 .
\]
Thus the left side of \eqref{estimate} is exactly $|H^i(D(V))|$.
We have $H^0(D(V))=0$. Indeed, if $v\in V$ represents a cocycle
in $D^0(V)$, the function $g\mapsto gv-v$ comes from $H$.
It is zero at $1$, so is zero on $X$. Hence $v\in V^X$.

To lower the degree embed $V$ in $I=\Map(E,V)$ by
$v\mapsto(g\mapsto gv)$ with action $(h f)(g)=f(gh)$.
Put $U=I/V$. The module $I$ is coinduced from the trivial subgroup.
Over $X$ it is a direct sum of such modules, one for each coset.
Also $I^X=\Map(H,V)$ with right translation. By Shapiro's lemma
\cite[Corollary~6.3.3]{Weibel}, positive cohomology vanishes
for $I$ over $E$ and $X$, and for $I^X$ over $H$. As
$(I^X)^H=I^E$, the complex $D(I)$ has zero cohomology.

Put $B=\im(I^X\to U^X)$. Taking $X$-cohomology gives
\[
  U^X/B\cong H^1(X,V),\qquad H^j(X,U)\cong H^{j+1}(X,V)\quad(j\ge1).
\]
These isomorphisms are $H$-equivariant by naturality of the
connecting maps. Put $P=C^\bullet(E,U)/C^\bullet(H,B)$. We have two short
exact sequences of complexes
\begin{align*}
 0&\to D(V)\to D(I)\to P\to0,\\
 0&\to C^\bullet(H,H^1(X,V))\to P\to D(U)\to0 .
\end{align*}
For the first, take cochains on $E$ of $0\to V\to I\to U\to0$
and divide termwise by the cochains on $H$ of
$0\to V^X\to I^X\to B\to0$. For the second, enlarge the denominator
from $C^\bullet(H,B)$ to $C^\bullet(H,U^X)$.
For $i\ge1$ the first sequence gives $H^i(D(V))\cong H^{i-1}(P)$ since $D(I)$
has zero cohomology. The second bounds the order of this group, giving
\[
 |H^i(D(V))|=|H^{i-1}(P)|
       \le |H^{i-1}(H,H^1(X,V))|\,|H^{i-1}(D(U))|.
\]
By induction the last factor is bounded by the product in
\eqref{estimate} with $j=2,\ldots,i$, because
$H^j(X,U)\cong H^{j+1}(X,V)$ for $j>0$. This proves \eqref{estimate},
including finiteness. For \eqref{absolute}, multiply the bound for
$|\coker a_i|$ by $|\im a_i|\le |H^i(H,V^X)|$.
\end{proof}

\subsection*{Two ways to use the estimate}

If $H^j(X,V)=0$ for $1\le j\le u$, then $a_i$ is an isomorphism
for $0\le i\le u$, by \eqref{estimate} in adjacent degrees.
For $p$-primary modules with $p\nmid |X|$ this holds in every degree.
Indeed multiplication by $|X|$ is invertible, so averaging over $X$
makes taking invariants exact. If $H^j(X,V)=0$ for all $0\le j\le u$,
then $H^i(E,V)=0$ for $0\le i\le u$ by \eqref{absolute}.

\section{Removing one degree at a time}\label{local}

Fix $N\ge3$ and a prime $p$. Write $k=\F_p$ and $T=T_p$. For an abelian
group $M$ put $M[m]=\{z\in M:mz=0\}$ and $M\dual=\Hom(M,T)$.
The group $T$ is divisible. Multiplication by $p$ is onto, and
multiplication by any prime other than $p$ is an automorphism.
Moreover $T[p^e]=p^{-e}\Z/\Z$ is cyclic of order $p^e$.
Thus $|M\dual|=|M|$ for finite abelian $p$-groups $M$, by decomposing
them into cyclic summands.

Identify $k$ with $T[p]$ by $1\mapsto 1/p+\Z$. For any finite
group $F$, the sequence $0\to k\to T\xrightarrow{p}T\to0$
gives, for $i\ge1$,
\begin{equation}\label{Tp}
 0\to H^{i-1}(F,T)/pH^{i-1}(F,T)\to H^i(F,k)
             \to H^i(F,T)[p]\to0 .
\end{equation}
In particular, vanishing in degrees $1,\ldots,u$ is equivalent
for $k$ and $T$. One direction uses $pT=T$ in degree one.
For the other, each $H^i(F,T)$ with $i>0$ is a finite $p$-group
by \eqref{T}, so it is zero if its $p$-torsion is zero.
The same initial vanishing then holds for every finite abelian
$p$-group with trivial action, by a composition series with factors
$k$ and the long exact sequence.

For a finite abelian $p$-group $V$ put $\HH^j(V)=H^j((V,+),T)$.
In particular $\HH^1(V)=V\dual$. Automorphisms act on this cohomology
by pullback along their inverses. We will use the fact that a central
extension of $V$ by $T$ splits whenever its middle group is abelian.
Indeed, for each cyclic summand choose a generator $v$ of order $m$.
If $\tilde v$ is
a lift, choose $t\in T$ with $mt=m\tilde v$. The adjusted lifts
$\tilde v-t$ have the required orders and commute, giving a section.
In particular $\HH^2(V)=0$ for cyclic $V$, since a central extension
of a cyclic group is abelian.

\begin{lem}[Auxiliary modules]\label{aux}
For these $N,p$ there is a nontrivial finite perfect group $B_p$ with
$H^i(B_p,k)=0$ for $1\le i\le N$. For each $e\ge1$ put
$R=\Z/p^e\Z$. There are a finite group $A$ mapping onto $B_p$ with
$p$-group kernel and a finite free $R$-module $L$ with $A$ acting $R$-linearly
such that
\begin{enumerate}
\item $H^i(A,k)=0$ for $1\le i\le N$, and $L$ has an $A$-fixed
vector $l$ belonging to an $R$-basis.
\item For finite $R$-modules $Y,Z$ with trivial $A$-action put
\[
  \RR^j(P,Z)=\ker\big(\HH^j(P\oplus Z)\to\HH^j(Z)\big),
                \qquad P=L\otimes_R Y ,
\]
using restriction to $Z$. Projection onto $Z$ splits this restriction.
Then
\begin{equation}\label{auxvan}
          H^i(A,\RR^j(P,Z))=0\qquad (0\le i<N,\ 1\le j\le N).
\end{equation}
\end{enumerate}
For $p>2N+1$ all prime divisors of $|B_p|$ are at most $p$.
\end{lem}

We prove the lemma in Section~\ref{auxsec}. The fixed vector $l$ lets
us embed $Y$ into $P$ by $y\mapsto l\otimes y$. At the same time \eqref{auxvan} with $j=1$
and $Z=0$ says that the dual $P\dual$ has no invariants and no
cohomology in degrees below $N$. The higher values of $j$ will
control the effect of using a quotient of $P$ as a group kernel.

\begin{prop}\label{step}
Let $Q$ be finite and $2\le n\le N$. Suppose $H^i(Q,T)=0$ for
$1\le i<n$.
There exists an epimorphism
\[
                E\onto Q\times B_p^{\,n-2}
\]
with $p$-group kernel such that $H^i(E,T)=0$ for $1\le i\le n$.
\end{prop}

\subsection{The criterion and the case \texorpdfstring{$n=2$}{n=2}}

We begin the proof of Proposition~\ref{step}. Consider an extension $1\to X\to E\to H\to1$ with $X$ an abelian
$p$-group and $H^i(H,T)=0$ for $1\le i<n$. Suppose
\begin{equation}\label{only}
 H^i(H,\HH^j(X))=0\quad
 (j\ge1,\ i+j\le n,\ (i,j)\ne(n-2,1)).
\end{equation}
Put $c=|H^{n-2}(H,X\dual)|$. Let $\infl_i:H^i(H,T)\to H^i(E,T)$ be inflation. By \eqref{estimate}, inflation is an isomorphism
through degree $n-2$ and
\begin{equation}\label{budget}
 |H^{n-1}(E,T)|\,|\ker\infl_n|\le c,\qquad
                   \infl_n\ \text{is surjective}.
\end{equation}
Indeed, the only exceptional pair in \eqref{only} has sum $n-1$.
At $i=n-1$ the left side of \eqref{estimate} contains the full
group $H^{n-1}(E,T)$ as cokernel, since $H^{n-1}(H,T)=0$.
At $i=n$ the product on the right is $1$.
Thus if we kill a subgroup of order $c$ in degree $n$, no new class
occurs in degree $n-1$ and precisely that subgroup is killed in
degree $n$.

For $n=2$ set $H=Q$. If $H^2(Q,T)\ne0$, choose a class $\beta$
of order $p^a>1$. It lifts to a class $x\in H^2(Q,M)$, where
$M=T[p^a]$. Indeed, the sequence $0\to M\to T\xrightarrow{p^a}T\to0$
gives
\[
  H^2(Q,M)\longrightarrow H^2(Q,T)\xrightarrow{p^a}H^2(Q,T),
\]
and $p^a\beta=0$. Represent $x$ by a central
extension $1\to M\to E\to Q\to1$. Its pullback along $E\to Q$
splits, with section $g\mapsto(g,g)$ of $E\times_Q E\to E$.
Thus $x$ and hence $\beta$ inflate to zero. To check \eqref{only}
there are just two groups to consider. We have $H^1(Q,M\dual)=0$
since $M\dual$ is a trivial finite $p$-group and $H^1(Q,T)=0$.
Also $\HH^2(M)=0$ since $M$ is cyclic. Now
$c=|M\dual|=p^a=|\langle\beta\rangle|$.
By \eqref{budget},
\[
         H^1(E,T)=0,\qquad H^2(E,T)\cong H^2(Q,T)/\langle\beta\rangle .
\]
The order of the group in degree two strictly decreases, so repetition
terminates. If it is zero to begin with, take the identity of $Q$. Composing
the maps preserves the property of having a $p$-group kernel.
This proves Proposition~\ref{step} in degree two.

\subsection{Constructing the extension for \texorpdfstring{$n\ge3$}{n at least 3}}

Set $r=n-2$. If $H^n(Q,T)=0$ take $E=Q\times B_p^r$ and use the
field K\"unneth formula and \eqref{Tp}. Otherwise choose a cyclic decomposition
\[
 H^n(Q,T)=\bigoplus_{\nu=1}^d\langle\beta_\nu\rangle,\qquad
 |\beta_\nu|=p^{e_\nu},\qquad M=\bigoplus_{\nu=1}^d T[p^{e_\nu}] .
\]
Each $\beta_\nu$ lifts as in degree two. Together the lifts give
$x_0\in H^n(Q,M)$ with trivial $Q$-action on $M$. Applying the
projection $M\to T[p^{e_\nu}]$ followed by inclusion in $T$
recovers $\beta_\nu$. Thus any pullback killing $x_0$ kills all
$\beta_\nu$, and $|M|=|H^n(Q,T)|$.

The problem is that $x_0$ has degree $n$, while a group extension
is classified by a class of degree two. We lower the degree by one
at each of $r$ steps, introducing one copy of $A$ per step.

Take $e=\max_\nu e_\nu$ and $R,A,L,l$ from Lemma~\ref{aux}.
Put $H_a=Q\times A^a$ for $0\le a\le r$ and $X_0=M$.
Inductively form exact sequences of $RH_a$-modules
\begin{equation}\label{steps}
    0\to X_{a-1}\xrightarrow{\iota_a} P_a\to X_a\to0,\qquad
    P_a=L\otimes_R Y_a,\qquad Y_a=\Map(H_{a-1},X_{a-1}).
\end{equation}
Here $H_{a-1}$ acts on $Y_a$ by $(h f)(g)=f(gh)$ and on $L$
trivially. The last $A$ acts on $L$ and trivially on $Y_a$ and
$X_{a-1}$. We take $X_a=\coker\iota_a$, where
\[
           \iota_a(z)=l\otimes u(z),\qquad u(z)(g)=gz .
\]
Here $u(hz)(g)=g(hz)=u(z)(gh)$ and $l$ is fixed, so the map
is equivariant. Choose a linear functional $\lambda:L\to R$ with
$\lambda(l)=1$. Then $w\otimes f\mapsto\lambda(w)f(1)$ is an
$R$-linear retraction.

We claim that we can choose $x_a\in H^{n-a}(H_a,X_a)$ with
$\partial_a x_a=\infl x_{a-1}$, using the exact sequence
\[
 H^{n-a}(H_a,X_a)\xrightarrow{\partial_a}
 H^{n-a+1}(H_a,X_{a-1})\xrightarrow{(\iota_a)_*}
 H^{n-a+1}(H_a,P_a).
\]
Indeed $Y_a$ is coinduced from the trivial subgroup of $H_{a-1}$.
Thus $u_*x_{a-1}=0$ over $H_{a-1}$ by Shapiro's lemma.
Inflate this equality to $H_a$ and apply the coefficient map
$y\mapsto l\otimes y$. This gives $(\iota_a)_*(\infl x_{a-1})=0$,
as required by exactness.

At the end $x_r\in H^2(H_r,X_r)$ represents an extension
with the specified $H_r$-action on the kernel
\cite[Theorem~6.6.3]{Weibel}
\[
                1\to X_r\to E\to H_r\to1 .
\]
Again $x_r$ pulls back to zero by the diagonal section. Let
$\rho_a:E\to H_a$ be the composite $E\to H_r\to H_a$. Then naturality gives $\rho_{a-1}^*x_{a-1}=\partial_a(\rho_a^*x_a)$,
where the connecting map on the right is now taken over $E$.
Descending induction gives $\rho_0^*x_0=0$. By Lemma~\ref{aux}
and K\"unneth, $A^r$ has zero $k$-cohomology in degrees $1,\ldots,N$,
hence zero $T$-cohomology there by \eqref{Tp}. Thus projection
$H_r\to Q$ induces an isomorphism through degree $N$ by
\eqref{estimate}. In particular $H_r$ has the required lower
vanishing, and every class of $H^n(H_r,T)$ inflates to zero on $E$.
Finally the kernel of $E\onto H_r\onto Q\times B_p^r$ is an extension
of $\ker(A\to B_p)^r$ by $X_r$, hence a $p$-group.

\subsection{Checking the criterion}\label{check}

We still have to show that no new classes occur on $E$.
For $H=H_r$, $X=X_r$ we check \eqref{only} and show that the
exceptional group has the same order as $H^n(H_r,T)$.

\smallskip\noindent\emph{The case $j=1$.}
Dualizing the split sequence of $R$-modules \eqref{steps} gives
\[
           0\to X_a\dual\to P_a\dual\to X_{a-1}\dual\to0 .
\]
By \eqref{auxvan} with $Z=0$
and \eqref{absolute} applied to the last $A$, we have
$H^i(H_a,P_a\dual)=0$ for $0\le i<N$. Thus $(X_a\dual)^{H_a}=0$
and for $1\le i<N$,
\[
 H^i(H_a,X_a\dual)\cong H^{i-1}(H_a,X_{a-1}\dual)
             \cong H^{i-1}(H_{a-1},X_{a-1}\dual).
\]
The first isomorphism is the connecting map read backwards.
For the second, the last $A$ acts trivially on $X_{a-1}\dual$,
a finite abelian $p$-group. Its positive $A$-cohomology through
degree $N$ vanishes by Lemma~\ref{aux}(1) and the coefficient
argument following \eqref{Tp}. Apply \eqref{estimate} to $H_a\to H_{a-1}$.
Since $r+1=n-1\le N-1$, we can iterate throughout the required range.
We obtain
\[
  H^i(H_r,X_r\dual)\cong
  \begin{cases}
     0 & i<r,\\
     H^0(Q,M\dual)=M\dual & i=r,\\
     H^1(Q,M\dual)=0 & i=r+1 .
  \end{cases}
\]
In particular $c=|M|=|H^n(H_r,T)|$.

\smallskip\noindent\emph{The case $j\ge2$.}
Since $n=r+2$, when $j\ge3$ we need only the degrees $u<r$.
When $j=2$ we also need $u=r$. We prove by induction on $a$
that for $1\le a\le r$, $2\le j\le N$ and $m\ge1$,
\begin{equation}\label{shift}
 H^u(H_a,\HH^j(X_a^{\oplus m}))=0
 \qquad\text{if }u<a\text{ or if }u=a\text{ and }j=2 .
\end{equation}
The multiplicity $m$ is included because several copies of the
preceding module arise in the induction. We cannot simply dualize
as before, since $\HH^j$ need not carry short exact sequences to
exact sequences.

\smallskip\noindent\emph{An exact complex of tuples.}
Take $m$ copies of \eqref{steps} and write the result as
\[
 0\to X\to P\xrightarrow{\pi} V\to0,\qquad
 X=X_{a-1}^{\oplus m},\quad P=P_a^{\oplus m},\quad V=X_a^{\oplus m}.
\]
Identify $X$ with $\ker\pi$. For $t\ge0$ let $C_t$ be the group
of $(t+1)$-tuples in $P$ with common image in $V$.
The first entry and successive differences give
\[
 C_t\cong P\oplus X^{\oplus t},\qquad
 (u_0,\dots,u_t)\longmapsto(u_0,u_1-u_0,\dots,u_t-u_{t-1}).
\]
With $B^t=\HH^j(C_t)$ there is an exact complex
\begin{equation}\label{cech}
  0\to\HH^j(V)\xrightarrow{\pi^*} B^0\to B^1\to B^2\to\cdots .
\end{equation}
Let $\delta_i:C_{t+1}\to C_t$ delete entry $i$, starting at zero.
The differential is $d^t=\sum_{i=0}^{t+1}(-1)^i\delta_i^*$.
The equality of the images in $V$ gives $d^0\pi^*=0$, and deleting
two entries in either order gives cancellation in $d^{t+1}d^t$.

For exactness, choose an $R$-linear section $\sigma$ of $\pi$.
Prepending $\sigma\pi u_0$ to a tuple gives a map $C_t\to C_{t+1}$.
Let $h_{t+1}$ be its pullback and put $h_0=\sigma^*$, $d^{-1}=\pi^*$.
Deleting the first entry undoes the insertion. Every other deletion
commutes with insertion after shifting the index by one. Hence
\[
 h_0d^{-1}=\id,\qquad h_{t+1}d^t+d^{t-1}h_t=\id_{B^t}\quad(t\ge0).
\]
In particular a cocycle $z\in B^t$ equals $d^{t-1}h_t(z)$.
The section need not be equivariant, since exactness can be checked
on the underlying abelian groups.

Projection to the differences induces, for $0\le v<N$,
\begin{equation}\label{diff}
 H^v(H_{a-1},\HH^j(X^{\oplus t}))\ \cong\ H^v(H_a,B^t).
\end{equation}
Indeed, the decomposition of $C_t$ is equivariant. Projection onto
$X^{\oplus t}$ gives a direct summand of $B^t$ with complement
$\RR^j(P,X^{\oplus t})$, where $P=L\otimes_R Y_a^{\oplus m}$.
This complement has zero cohomology in the indicated range by
\eqref{auxvan} for the last $A$ and then \eqref{absolute} for $H_a$.
Here the last $A$ acts trivially on both $Y_a$ and $X$.
On the other summand, $\HH^j(X^{\oplus t})$ is a finite abelian
$p$-group by \eqref{T}, since $j>0$, and the last $A$ acts trivially.
Thus we can drop that factor just as in the case $j=1$.
For $t=0$, \eqref{diff} gives $H^v(H_a,B^0)=0$ for $v<N$ since
$\HH^j(0)=0$.

\smallskip\noindent\emph{The first step, $a=1$.}
The inclusion into $B^0$ proves the assertion for $u=0$.
For $j=2$ use $0\to\HH^2(V)\to B^0\to\ker d^1\to0$.
Since both $H^0(H_1,B^0)$ and $H^1(H_1,B^0)$ vanish, we have
\[
 H^1(H_1,\HH^2(V))\cong(\ker d^1)^{H_1}
          =\ker\big((B^1)^{H_1}\to(B^2)^{H_1}\big).
\]
Since $X=M^{\oplus m}$ has trivial action, \eqref{diff} identifies this
kernel with that of
\[
 \HH^2(X)\xrightarrow{\ \pr_2^*-(+)^*+\pr_1^*\ }\HH^2(X\oplus X).
\]
Here $+$ is addition on $X$. Indeed, deleting the first, second
or third entry of a triple with successive differences $v,w$
leaves the difference $w,v+w$ or $v$, respectively.

To see that this kernel is zero, let $f$ be a normalized $2$-cocycle
representing a class in it, so $f(0,v)=f(v,0)=0$. Then
$\pr_2^*f-(+)^*f+\pr_1^*f$ is a coboundary on $X\oplus X$.
Every such coboundary is symmetric in its two arguments, since it
has the form $b(y)+b(z)-b(y+z)$. Evaluating on $(v,0),(0,w)$
and in the reverse order gives $-f(v,w)=-f(w,v)$. Thus the extension is abelian. Indeed the product of $(a,v)$ and
$(b,w)$ in it is $(a+b+f(v,w),v+w)$, symmetric in the two factors.
Hence the extension splits by divisibility of $T$. This proves \eqref{shift} for $a=1$.

\smallskip\noindent\emph{The induction step.}
Let $a\ge2$. In \eqref{cech} it suffices to have
$H^{u-t}(H_a,B^t)=0$ for $0\le t\le u$. Indeed, writing
$Z^t=\ker(B^t\to B^{t+1})$, so that $Z^0\cong\HH^j(V)$, we see that the sequences
$0\to Z^t\to B^t\to Z^{t+1}\to0$ give surjections
\[
 H^{u-t-1}(H_a,Z^{t+1})\onto H^{u-t}(H_a,Z^t)\qquad(t<u),
\]
and $(Z^u)^{H_a}\subseteq(B^u)^{H_a}=0$. Thus the surjections lead
from zero to $H^u(H_a,\HH^j(V))$.

It remains to check the required vanishing. We have $u\le a\le r<N$,
so \eqref{diff} applies. It gives zero for $t=0$. For $1\le t\le u$
the group on the left of \eqref{diff} is
$H^{u-t}(H_{a-1},\HH^j(X_{a-1}^{\oplus mt}))$ when $v=u-t$.
We have $u-t<a-1$ unless $u=a$ and $t=1$, in which case $j=2$.
Thus induction with multiplicity $mt$ gives zero in both cases.
This proves \eqref{shift}.

\clearpage
We have verified \eqref{only} for $H=H_r$, $X=X_r$ by taking
$a=r$, $m=1$. Since the kernel of inflation in degree $n$ has
order $c$, \eqref{budget} forces $H^{n-1}(E,T)=0$. Inflation in
degree $n$ is both surjective and zero, so $H^n(E,T)=0$.
The lower degrees vanish by the isomorphisms through degree $n-2$. This completes the proof of
Proposition~\ref{step}.\hfill$\square$

\smallskip\noindent\emph{The first example, $n=3$.}
Suppose $H^3(Q,T)\ne0$. Only one embedding $M\ip P_1$ is needed. The connecting map
takes $x_1\in H^2(Q\times A,P_1/M)$ to the inflation of $x_0$
in degree three. With $H=Q\times A$ and $X=P_1/M$, the only
nonzero group allowed in \eqref{only} is $H^1(H,X\dual)\cong M\dual$.
Its order is exactly $|H^3(H,T)|$. Since inflation kills all of
$H^3(H,T)$, \eqref{budget} forces $H^2(E,T)=0$ and surjectivity
forces $H^3(E,T)=0$.

\section{Construction of the auxiliary modules}\label{auxsec}

We now prove Lemma~\ref{aux}. We first use scalar multiplication to
exclude fixed cohomology classes. A shear will then eliminate the remaining
classes supported on the fixed summand. Tensoring $N$ copies of the resulting
module will give vanishing through degree $N-1$.

\subsection{Scalar actions on abelian groups}

Let $K=\F_{p^f}$ and $\Delta=K^\times$. For a finite abelian
$p$-group $V$ with a $\Delta$-action, suppose that $V/pV$ and $V[p]$
are sums of copies of $K$ with scalar action $t\cdot v=t^c v$ for
some fixed nonzero integer $c$. We claim that
\begin{equation}\label{weight}
      H^j(V,k)^\Delta=0\qquad (0<|c|j<f(p-1)).
\end{equation}

The ring $H^*(V,k)$ is generated by
$\Hom(V/pV,k)$ in degree one and a natural copy of
$\Hom(V[p],k)$ in degree two. Indeed, the second space is
$V\dual/pV\dual$, embedded by \eqref{Tp}. Restriction of characters
to $V[p]$ gives the identification. In fact, on a cyclic summand
generated by $v$ of order $p^d$, a character with value $z\in T[p^d]$
at $v$ has value $p^{d-1}z$ at $p^{d-1}v$. This realizes the
surjection $T[p^d]\to T[p]$ with kernel $pT[p^d]$.

For a nontrivial cyclic summand $C=\langle v\rangle$, we have $\HH^2(C)=0$, so this
gives all of $H^2(C,k)$. Recall why the ring for $C$ is generated
in degrees one and two. The usual periodic $kC$-resolution of $k$
alternates multiplication by $v-1$ and by $\sum_{g\in C}g$
\cite[\S6.2]{Weibel}. Applying $\Hom_{kC}(-,k)$ gives zero
differentials. Shifting the resolution by two and using the identity
on each copy of $kC$ lifts the nonzero class of degree two. Thus
multiplication by this class, computed by composition of lifts,
is an isomorphism from degree $i$ to degree $i+2$ for all $i\ge0$.
The field K\"unneth formula for the cyclic summands proves the
assertion for $V$. This also works for $p=2$, when some generators
may be redundant.

The cyclic group $\Delta$ has order prime to $p$, so its action
diagonalizes over an algebraic closure. The eigenvalues of scalar
multiplication by $t^c$ on $K$ are $t^{cp^a}$ for $0\le a<f$,
by the Frobenius embeddings of $K$. On either of the two generating
spaces above we take the dual, which inverts the eigenvalues.
Products of eigenvectors span the cohomology. Thus the eigenvalues
in degree $j>0$ are powers of $t$ with exponents of the form
$-c\sum_{\nu=1}^d p^{a_\nu}$ with $1\le d\le j$.
For a generator $t$ of $\Delta$, this could give $1$ only if a
sum of $h=|c|d$ powers of $p$ were divisible by $p^f-1$.
Suppose such a sum exists. Cyclically shift all its exponents by
$u$ modulo $f$, for $0\le u<f$. Each new sum is still positive
and divisible by $p^f-1$, since modulo $p^f-1$ the shift amounts to
multiplication by $p^u$. Adding the $f$ sums gives
\[
            f(p^f-1)\le h(1+p+\cdots+p^{f-1}).
\]
Thus $h\ge f(p-1)$, proving \eqref{weight}.

\clearpage
\subsection{A perfect group with a central scalar subgroup}

Choose $f$ with $f(p-1)>2N$, taking $f=1$ for $p>2N+1$.
Let $S=\SL_2(K)$. Our choice gives $|K|>3$, so choose $t\in\Delta$
with $t^2\ne1$. To check perfectness, observe that commutators
with $\operatorname{diag}(t,t^{-1})$ send an upper unitriangular
matrix with entry $x$ to one with entry $(t^2-1)x$. This gives
the entire upper unitriangular subgroup, and likewise the lower
one. Together they generate $S$.
The upper unitriangular subgroup $U_0\cong(K,+)$ is a Sylow
$p$-subgroup since $|S|=p^f(p^{2f}-1)$. Restriction to $U_0$
is injective since transfer after restriction is multiplication
by $[S:U_0]$, invertible in $k$. Conjugation by a diagonal matrix
acts trivially on $H^i(S,k)$ and preserves $U_0$. Thus every restricted
class is fixed by all the scalars $t^2$, $t\in\Delta$.
Now \eqref{weight} with $c=2$ gives
$H^i(S,k)=0$ for $1\le i\le N$.

We need a central copy of $\Delta$ in a perfect group. To obtain
one, let $S$ act on its $b=|S|$ elements by left translation and put
\[
 D=\{(t_1,\dots,t_b)\in\Delta^b:\textstyle\prod_i t_i=1\},
                   \qquad B=D\rtimes S .
\]
To prove that $B$ is perfect it suffices to show that
$D_S=D/[S,D]$ is trivial, since $S$ is perfect. In this quotient
a tuple has the same image as each of its translates.
Write $e_i(t)$ for the tuple in $\Delta^b$ with
$t$ in position $i$ and $1$ elsewhere. For fixed $i,t$, the map
\[
       S\longrightarrow D_S,\qquad
       g\longmapsto [e_{gi}(t)e_i(t)^{-1}]
\]
is a homomorphism. Indeed, if $d_g=e_{gi}(t)e_i(t)^{-1}$ then
$d_{gh}=d_g\,g(d_h)$, which has image $[d_g][d_h]$ in $D_S$. This
homomorphism into an abelian group is zero by perfectness of $S$.
By transitivity all coordinate differences therefore vanish in
$D_S$. They generate $D$, which proves the assertion.
Since $p\nmid|D|$, averaging identifies the cohomology of $B$
over $k$ with that of $S$.

Since $p^f-1$ divides $|S|=p^f(p^{2f}-1)$, every constant tuple
$(t,\ldots,t)$ lies in $D$ and is central in $B$. We identify
$\Delta$ with this subgroup. Take $B_p=B^N$. The group $B_p$
is perfect and has the required vanishing by K\"unneth.
For $f=1$, all primes dividing $p(p-1)(p+1)$ are at most $p$,
since here $p$ is odd. This proves the prime bound.

\subsection{The module and the vanishing argument}

We can lift the scalar action of $\Delta$ on $K$ to an action on
$R^f$, for $R=\Z/p^e\Z$. Lift the matrix of a generator to
$g\in\mathrm{GL}_f(R)$. With $m=p^f-1$, $g^m$ has $p$-power
order, since the kernel of reduction modulo $p$ is a $p$-group.
Indeed the filtration $1+p^i\operatorname{Mat}_f(R)$, $1\le i\le e$,
has successive quotients isomorphic to additive matrix groups
over $k$. Choose a multiple $a$ of $f$ with $(g^m)^{p^a}=1$.
Then $g^{p^a}$ has $m$th power one and still reduces to the original
generator since $p^a\equiv1\bmod m$. This gives the required lift.

Use $W=(R^f)^b$ with $D$ acting by the lifted scalars and
$S$ permuting the blocks. Set
\[
 W^*=\Hom_R(W,R),\quad J=W^*\rtimes B,\quad U=R\oplus W,\quad
 A=J^N,\quad L=U^{\otimes_R N}.
\]
On $W^*$ the action is $(b'\lambda)(w)=\lambda((b')^{-1}w)$.
On $U$ we have $b'(a,w)=(a,b'w)$ for $b'\in B$, and
$\lambda\in W^*$ acts by the shear
$g_\lambda(a,w)=(a+\lambda(w),w)$. This is an action of $J$ since
$b'g_\lambda(b')^{-1}=g_{b'\lambda}$ for $b'\in B$.
Each copy of $J$ acts on its own tensor factor.
Thus $l=(1,0)^{\otimes N}$ is fixed and belongs to a basis.
The map $A\onto B_p$ has kernel $(W^*)^N$, a $p$-group.

On $W^*/pW^*$ and $W^*[p]$ the diagonal $\Delta$ acts by inverse
scalars. Indeed, the trace pairing $(x,y)\mapsto\operatorname{Tr}_{K/k}(xy)$
identifies the dual of $K$ with $K$, and the dual action sends
$y$ to $t^{-1}y$. Both spaces are isomorphic to the dual of $W/pW$,
the second via multiplication by $p^{e-1}$ on $W^*$.
By \eqref{weight}, $H^j(W^*,k)^\Delta=0$ for
$1\le j\le N$. Since $\Delta$ is normal in $B$ of order prime
to $p$, the two consequences of Lemma~\ref{inf} give
$H^i(B,H^j(W^*,k))=0$ in every degree $i$ for these $j$.
Thus in \eqref{absolute} for $J\to B$ only $j=0$ could contribute
in total degrees $1,\ldots,N$. That factor is $|H^i(B,k)|=1$
as well. This gives the desired vanishing for $J$ and then for
$A$ by K\"unneth.

\clearpage
\subsection{Why the tensor product works}

It remains to prove \eqref{auxvan}. Fix $j,Y,Z$ as in the lemma
and put $F(P)=\RR^j(P,Z)$ for any finite $R$-module $P$. This is a contravariant functor of
$P$, using the identity on $Z$. In particular $F(0)=0$.
For any finite $R$-module $V$, decompose
\[
 U\otimes_R V=V\oplus(W\otimes_R V),\qquad
                \pi:U\otimes_R V\to V .
\]
We have
\begin{equation}\label{project}
       F(U\otimes_R V)^\Delta=\pi^*F(V).
\end{equation}
Here $\Delta$ acts only on $W$. Decompose $V$ into cyclic
$R$-modules. Each summand $R/p^dR$ gives a summand $W/p^dW$
of $W\otimes_R V$. Its reduction modulo $p$ is $W/pW$ and
multiplication by $p^{d-1}$ identifies $W/pW$ equivariantly with
its $p$-torsion. Thus \eqref{weight} applies with $c=1$.
The field K\"unneth formula gives
\[
 H^j\big((V\oplus Z)\oplus(W\otimes_R V),k\big)^\Delta
 \cong\bigoplus_{u+v=j}
      H^u(V\oplus Z,k)\otimes_k H^v(W\otimes_R V,k)^\Delta.
\]
Only $v=0$ contributes, so every invariant comes from $V\oplus Z$.
For coefficients $T$, restriction to $V\oplus Z$ is split by
projection. If its kernel contained a nonzero invariant, it would
contain one of order $p$, since $j>0$ and \eqref{T} applies. Lift that class to mod-$p$ cohomology
using \eqref{Tp} and average the lift over $\Delta$. The averaged
lift comes from $V\oplus Z$, so its image does too. Such a class
in the kernel must be zero. Thus also for $T$ every invariant
comes from $V\oplus Z$. Taking the kernels of restriction to $Z$
gives \eqref{project}.

Write $J_a$ for the $a$th copy of $J$ and $P=L\otimes_R Y$.
We claim that for $1\le a\le N$ and $v\ge0$,
\begin{equation}\label{nofix}
       H^v(J_1\times\cdots\times J_{a-1},F(P))^{J_a}=0 .
\end{equation}
Write $P=U\otimes_R V$ with the $a$th factor displayed, so
$V$ is the tensor product of $Y$ with all the remaining copies of $U$. All maps
below commute with the first $a-1$ factors. Invariants under the
diagonal $\Delta$ inside $J_a$ commute with the cohomology of
the earlier factors. Indeed the averaging idempotent splits the
cochain complex into two summands and its image is the complex
with invariant coefficients. Hence by \eqref{project} a $J_a$-fixed
class has the form $\pi^*y$ with
$y\in H^v(J_1\times\cdots\times J_{a-1},F(V))$.

Choose $w\in W$ and
$\lambda\in W^*$ with $\lambda(w)=1$. Set $\iota(v')=(0,w\otimes v')$
and $g=g_\lambda\otimes\id_V$. Then $\pi\iota=0$ and
$\pi g\iota=\id_V$. The pullback $g^*$ is the action of $g^{-1}$,
so it fixes $\pi^*y$. Hence
\[
              0=\iota^*\pi^*y=\iota^*g^*\pi^*y=y ,
\]
where $F(\pi\iota)=0$ since $\pi\iota$ factors through the zero
module and $F(0)=0$. This proves
\eqref{nofix}.

Inductively $H^i(J_1\times\cdots\times J_a,F(P))=0$ for $i<a$.
For $a=1$ use \eqref{nofix}. For $a>1$ apply \eqref{absolute}
with kernel the first $a-1$ factors. Its right side is a product
of the orders of the groups
\[
 H^{i-v}\big(J_a,H^v(J_1\times\cdots\times J_{a-1},F(P))\big)
                   \qquad(0\le v\le i).
\]
For $v<a-1$ the inner group vanishes by induction. Since $i<a$,
the only remaining possibility is $v=i=a-1$, which vanishes by
\eqref{nofix}. Taking $a=N$ proves Lemma~\ref{aux}.\hfill$\square$

\clearpage

\section{Combining the primes}\label{global}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix $N\ge3$. Choose $c\ge2N+1$ at least as large as all primes
dividing the orders of the finitely many $B_p$ with $p\le2N+1$.
For $2N+1<p\le c$ every prime dividing $|B_p|$ is already at most
$c$ by Lemma~\ref{aux}. Thus, with products over primes, the group
\[
       Q_*=\prod_{p\le c}B_p^m,\qquad
       m=\sum_{n=3}^N(n-2)=\frac{(N-1)(N-2)}2
\]
is nontrivial and perfect, and all its prime divisors are at most
$c$. The point of the construction of $B_p$ is that it is fixed
before we know any of the exponents in Section~\ref{local}.

For each $p\le c$ start with $Q(p)=\prod_{q\le c,\,q\ne p}B_q^m$.
Since it is perfect, $H^1(Q(p),T_p)=\Hom(Q(p),T_p)=0$. Apply
Proposition~\ref{step} in order for $n=2,\ldots,N$, each time
to the group just obtained. At stage $n$ the input has vanishing
through $n-1$, and the output has vanishing through $n$.
Each step adds $n-2$ factors $B_p$ to the quotient even if the group
in degree $n$ already vanishes. If the current group maps onto
$Q(p)\times B_p^t$ with $p$-group kernel, the next one maps onto
$Q(p)\times B_p^{t+n-2}$ with $p$-group kernel by composition.
Indeed, the kernel of the composite is an extension of the two
kernels. The sum defining $m$ ensures that we end with precisely the
missing $m$ copies of $B_p$. Thus at each prime we have
\[
 \rho_p:E_p\onto Q_*,\qquad K_p=\ker\rho_p
      \text{ a }p\text{-group},\qquad H^i(E_p,T_p)=0
                                      \quad(1\le i\le N).
\]

Take the fibre product
\[
       G=\{(g_p)\in\prod_{p\le c}E_p:
                    \rho_p(g_p)\text{ is independent of }p\}.
\]
It maps onto $Q_*$, since we can lift the same element to each
$E_p$ separately. Hence $G\ne1$. The kernel is $\prod_{p\le c}K_p$,
so no prime above $c$ divides $|G|$. For each $p\le c$ the projection
$G\to E_p$ is onto, since the image in $Q_*$ of any given element
of $E_p$ can be lifted to all the other factors. Its kernel is
$\prod_{q\le c,\,q\ne p}K_q$, of order prime to $p$.
Inflation therefore gives
\[
        H^i(G,T_p)\cong H^i(E_p,T_p)=0\qquad(1\le i\le N).
\]
At primes above $c$ positive cohomology vanishes by averaging.
This proves \eqref{goal}. For each $3\le j\le N+1$ every primary
subgroup of $H^j(G,\Z)$ is zero by \eqref{T}. Hence $H^j(G,\Z)=0$.
The reduction using Cruz--Marczinzik in Section~1 gives the assertion
in the two remaining degrees. In fact $H^1(G,T_p)=0$ was proved
directly as well, so degree two also follows from \eqref{T}.
\end{proof}

For instance, taking $N=9$ gives a nontrivial finite group with
$H^i(G,\Z)=0$ for every $1\le i\le10$.

\end{document}